\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{navy}{HTML}{183848}
\definecolor{link}{HTML}{155B60}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Face avoidance in random antichains of the cubical poset},pdfauthor={Luca Pezzullo},pdfsubject={Asymptotic enumeration of antichains and order ideals},pdfkeywords={cubical poset, antichains, order ideals, graph containers, asymptotic enumeration}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\setlist{nosep,leftmargin=1.6em,topsep=4pt,itemsep=2.5pt}
\newcommand{\pr}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cLog}{\log_2}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\LL}{\mathcal L}
\newcommand{\rc}{R_r}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ep}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Zed}{\mathcal Z}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\fontsize{19.5}{23}\selectfont\bfseries\color{navy}Face avoidance in random antichains\\[2pt]of the cubical poset\par}
\vspace{3mm}
{\large Luca Pezzullo\par}
\vspace{.9mm}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[1.4mm]
20 December 2026
\end{center}
\vspace{1mm}
\begingroup\small
\noindent\textit{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT. It contributed to the mathematical constructions, the derivation and internal checking of the proofs, the design, implementation and execution of finite checks, and the drafting, translation and revision of the manuscript.
\par\medskip
\noindent\textbf{Abstract.}
Let $p$ be the probability that every member of a uniform random antichain of nonempty faces of the $r$-cube is disjoint from a prescribed $k$-face. Put $m=\lfloor r/3\rfloor$, $q=2^{m-r}$ and $B=[x^m](1+x)^{r-k}(2+x)^k$. We give a multiplicative asymptotic formula for $p$ with relative error $O((r-k)B r^4 q^3)$, uniformly for $0\le k<r$. The corrections come from individual faces and pairs of faces in the two ranks adjacent to the centre. We compute the first omitted term for facets and show that the uniform error bound is sharp in order. We determine exactly when the pair correction may be omitted and compute the transition profile near $k=\theta_*r-c_*\ln r$, where $\theta_*\approx0.59449$ and $c_*\approx5.50851$. We also obtain a three-rank expansion to every fixed order. For a uniform order ideal we determine the probability of a deviation beyond these ranks to relative error $O(r^3q)$. Its base-two logarithm is $-2r^2/9+O(r)$.
\par\endgroup

\section{The cost of avoiding a face}\label{sec:main}
A vertex of $Q_r=\{0,1\}^r$ belongs to exactly $\binom rj$ faces of dimension $j$. Forbidding this vertex removes a fraction $2^{j-r}$ of rank $j$. At a largest rank this fraction is exponentially small. We ask how the loss of those choices affects the number of antichains, and how the answer changes as the forbidden set grows from a vertex to a facet.

A nonempty face is a word in $\{0,1,*\}^r$, identified with its vertex set. Its dimension is its number of stars. Order the faces by inclusion, so the two bits are incomparable and both lie below a star. For $V\subseteq Q_r$ let $P(V)$ consist of all nonempty faces contained in $V$, including $Q_r$ itself if $V=Q_r$. Write $A(V)$ for the number of antichains, including the empty one. Equivalently, $A(V)$ counts ideals (downward closed sets), by taking maximal elements in one direction and downward closure in the other. Write $U(V)$ for the number of ideals whose vertex set is exactly $V$. Removing the mandatory vertices identifies these ideals with arbitrary ideals on the positive-dimensional faces of $P(V)$.

Fix a $k$-face $C$, put $a=r-k$ and $V_C=Q_r\setminus C$. The order $P(V_C)$ is obtained by deleting every face meeting $C$. Define
\[
 a_r=A(Q_r),\qquad a_{r,k}=A(V_C),\qquad
 u_r=U(Q_r),\qquad L_{r,k}=U(V_C).
\]
The ratio $a_{r,k}/a_r$ is the avoidance probability. Under the second convention, $L_{r,k}/u_r$ is the probability of avoiding $C$ among positive-dimensional faces in a uniform ideal containing all vertices. Both ratios depend only on $r,k$ by symmetry.

Write $r=3m+s$ with $0\le s\le2$. Set
\[
 h=r-m,\qquad q=2^{-h},\qquad \rc=\binom rm,\qquad
 n_j=|\LL_j|=2^{r-j}\binom rj,
\]
where $\LL_j$ denotes rank $j$ of the full cube. The ratio $n_{j+1}/n_j=(r-j)/(2j+2)$ shows that $n_m$ is maximal, with $n_{m+1}=n_m$ exactly for $s=2$. In particular $qn_m=\rc$. We use $\log$ for the binary logarithm and $\ln$ for the natural logarithm. All estimates are uniform in $0\le k<r$ unless a narrower range is specified.

\subsection{Single faces and pairs}
Call a coordinate a \emph{mismatch} of a face if the face and $C$ fix it to opposite bits. A face is allowed, that is, disjoint from $C$, exactly when it has a mismatch. Put
\begin{equation}\label{eq:b}
 b_j=[x^j](1+x)^a(2+x)^k,\qquad B=B_{r,k}=b_m .
\end{equation}
The number of $j$-faces meeting $C$ is $b_j$. A coordinate fixed by $C$ allows agreement or a star, and a free one allows either bit or a star.

For $V=Q_r$ or $V=V_C$, use centre $l=m$ with one exception. When $V=V_C$ and $a=1$, regard $V$ as a full $(r-1)$-cube and take $l=\lfloor(r-1)/3\rfloor$. Write $Y$ for rank $l$ of $P(V)$ and $X_-,X_+$ for ranks $l-1,l+1$. We may take $r\ge9$ throughout. For $x\in X=X_-\cup X_+$ put
\[
 N(x)=\{y\in Y:x\subset y\ \text{or}\ y\subset x\},\qquad w_x=2^{-|N(x)|}.
\]
Write $N(S)=\bigcup_{x\in S}N(x)$. An omission just below $Y$ forces the absence of all its neighbours in $Y$. An inclusion just above $Y$ forces their presence. Either decision alone permits $2^{|Y|}w_x$ configurations on $Y$.

Let $E_{\mathrm s}$ and $E_{\mathrm o}$ consist of the unordered pairs of distinct points of $X$ with intersecting neighbourhoods, on the same side and on opposite sides of $Y$, respectively. Define
\begin{align}
 W(V)&=\sum_{x\in X}w_x,\label{eq:w}\\
 \Psi(V)&=\sum_{\{x,z\}\in E_{\mathrm s}}w_xw_z
       -\sum_{\{x,z\}\in E_{\mathrm o}}w_xw_z-\tfrac12\sum_{x\in X}w_x^2.\label{eq:psi}
\end{align}
Set $\Delta=W(Q_r)-W(V_C)$ and $\Pi=\Psi(Q_r)-\Psi(V_C)$. Section~\ref{sec:eval} evaluates these corrections by binomial sums.

\begin{theorem}[Uniform deletion cost]\label{th:deletion}
For either $p=a_{r,k}/a_r$ or $p=L_{r,k}/u_r$, as $r\to\infty$,
\begin{equation}\label{eq:main}
 p=2^{-B}\exp(-\Delta-\Pi)\bigl(1+O(aB r^4 q^3)\bigr).
\end{equation}
The relative error is also $O(r^4 q^3 n_m)=O(r^4(3/4)^r)$. In particular,
\[
                         -\log p=B(1+O(aq)).
\]
\end{theorem}

Proposition~\ref{prop:third} shows that the error order is sharp for facets. For a vertex the ratio of the local to the global error scales in \eqref{eq:main} is $aB/n_m=rq$. This gain comes from cancelling the parts of the two logarithms supported away from the deleted region.

\subsection{The expansion to higher orders}
For the same choice of centre let $M(V)=|Y|$. Define the polynomial
\begin{equation}\label{eq:F}
 F_V(z)=
 \sum_{\substack{S\subseteq X\\ N(S\cap X_-)\cap N(S\cap X_+)=\varnothing}}
      2^{-|N(S)|} z^{|S|},\qquad
 c_j(V)=[z^j]\ln F_V(z).
\end{equation}
The logarithm is a formal series about zero, since $F_V(0)=1$. Its coefficients through degree $j$ use only sets $S$ of size at most $j$. Thus all terms in the expansion below are specified by the incidence relations in three ranks. Put $\delta_j=c_j(Q_r)-c_j(V_C)$.

\begin{theorem}[Three-rank expansion]\label{th:counts}
For every fixed integer $t\ge1$, for $T=A$ or $U$ and for either choice of $V$ and $p$ above,
\begin{align}
 \ln T(V)&=(\ln 2)M(V)+\sum_{j=1}^t c_j(V)
                +O_t(n_m r^{2t} q^{t+1}),\label{eq:enum}\\
 -\ln p&=(\ln 2)B+\sum_{j=1}^t\delta_j
                +O_t(a B r^{2t} q^{t+1}).\label{eq:localcost}
\end{align}
Here $c_1=W$ and $c_2=\Psi$. If both sums are instead taken through $J=\lfloor r/12\rfloor$, both remainders are $O(2^{-\kappa r^2})$ for some absolute $\kappa>0$.
\end{theorem}

The centre convention gives $M(Q_r)-M(V_C)=B$, even for a deleted facet. Indeed when $r=3m$ the remaining cube has equal ranks $m-1,m$, and otherwise its centre stays at $m$. The local bound in \eqref{eq:localcost} will follow from a coefficient estimate for the difference before truncation. Theorem~\ref{th:deviation} gives a separate, sharp estimate of the probability of a deviation outside the three ranks. No convergence of the entire series $\ln F_V(z)$ at $z=1$ is assumed.

\subsection{How large are the corrections?}\label{sec:smallface}
Set
\[
 H=a[x^{m-1}](1+x)^{a-1}(2+x)^k,\qquad
 \alpha=q/2,\qquad \beta=2^{-2(m+1)}=2^{s-2}q .
\]
The number $H$ counts the $(m-1)$-faces with exactly one mismatch. Each loses one neighbour at rank $m$ upon deletion. All other surviving $(m-1)$-faces keep every neighbour. An allowed upper face keeps all its facets. Consequently, whenever $a\ge2$,
\begin{equation}\label{eq:Delta}
                 \Delta=\alpha(b_{m-1}-H)+\beta b_{m+1}.
\end{equation}
Losing one neighbour doubles the number of central configurations compatible with this omission. This accounts for the minus sign in front of $H$.

\begin{lemma}[Size of the affected ranks]\label{lem:boundary}
One has
\begin{equation}
 b_{m-1}\le B,\qquad b_{m+1}\le2B,\qquad
 (m-k)B\le H\le\min(a,m)B,\qquad
 aB=O(n_m).\label{eq:Hbounds}
\end{equation}
Moreover $|\Delta|=O(aqB)$ and $|\Pi|=O(a r^2 q^2 B)$.
\end{lemma}
\begin{proof}
After division by $2^k$, the $b_j$ are elementary symmetric sums in $r$ weights in $\{1/2,1\}$. Extending each $j$-set by one unused weight gives
\[
 \frac{r-j}{2(j+1)}\le \frac{b_{j+1}}{b_j}\le\frac{r-j}{j+1}.
\]
This proves the adjacent bounds. Each face counted by $H$ extends uniquely to a forbidden $m$-face by freeing its mismatch. Conversely each star of such an $m$-face in a position fixed by $C$ gives one such facet. This gives the stated bounds on $H$. For a uniform $m$-set of star positions, let $Z$ count those among the $a$ positions fixed by $C$. With $(x)_i=x(x-1)\cdots(x-i+1)$ and $(x)_0=1$,
\begin{equation}\label{eq:Bbound}
 \frac{B}{n_m}=2^{-a}\E 2^Z
      =2^{-a}\sum_{i=0}^a\binom ai\frac{(m)_i}{(r)_i}
      \le\left(\frac{1+m/r}{2}\right)^a\le(2/3)^a .
\end{equation}
The equality counts subsets of the selected positions. This gives $aB=O(n_m)$.

For $a\ge2$ mark all forbidden sites on the two adjacent ranks and all $H$ surviving sites that lose a neighbour. All unmarked sites retain their neighbourhoods. Only marked sites and pairs with a marked endpoint affect the differences. There are $O(aB)$ marks and each site belongs to $O(r^2)$ pairs by the incidence degrees. The weights in either order are at most $q$. For $a=1$, $B=n_m-2^{r-1-m}\binom{r-1}m\ge n_m/2$. In both full cubes all weights are $O(q)$ and the adjacent ranks have size $O(n_m)$. These observations give both correction bounds.
\end{proof}

Taking $t=2$ in \eqref{eq:localcost} now gives Theorem~\ref{th:deletion}, since $n_m\le3^r$ and $3h\ge2r$. For fixed $k$ we have
\begin{equation}\label{eq:fixed}
 \frac{B}{\rc}\longrightarrow(5/3)^k,\qquad
 \frac{-\log p}{B}=1-\frac{rq}{6\ln 2}+O_k(q).
\end{equation}
Indeed, if $Z'$ counts the chosen star positions among the $k$ free positions of $C$, then $B/\rc=\E 2^{k-Z'}$. At fixed $k$ the membership indicators converge jointly to independent Bernoulli variables of mean $1/3$, since the probability of including any $i$ specified positions is $(m)_i/(r)_i$. Also $H=(m+O_k(1))B$. Substitution in \eqref{eq:Delta} and \eqref{eq:main} gives \eqref{eq:fixed}.

For a vertex $B=\rc$, while for an edge $B=(2-m/r)\rc=(5/3+s/(3r))\rc$. For a vertex, $\Pi=o(1)$ since $r^3q^2\rc\le r^3 2^{-r/3}$. Thus
\[
 p\sim 2^{-\rc}\exp\left\{q\rc\left(
 \frac m2-\frac{m}{2(h+1)}-2^{s-2}\frac{h}{m+1}\right)\right\}.
\]
The exponential factor diverges. Indeed, Stirling's formula gives $q\rc=\Theta((3/2^{4/3})^r/\sqrt r)$. Even this first example requires the first correction for a multiplicative equivalent.

\subsection{A sharp criterion for omitting the pair term}
For $0\le\theta\le1$ let $x=x(\theta)$ be the positive solution of
\[
       2x^2+3(1-\theta)x-2=0 .
\]
Define
\begin{equation}\label{eq:rate}
 f_*(\theta)=(1-\theta)\ln(1+x)+\theta\ln(2+x)
                       -\tfrac13\ln x-\tfrac43\ln2 .
\end{equation}
This function has a unique zero $\theta_*$ in $(0,1)$, as shown in Section~\ref{sec:threshold}. Set $c_*=5/(2f_*'(\theta_*))$ and $k_*(r)=\theta_*r-c_*\ln r$.

\begin{theorem}[Pair threshold]\label{th:threshold}
For either ratio in Theorem~\ref{th:deletion} and any sequence $0\le k=k(r)<r$,
\begin{equation}\label{eq:threshold}
 p\sim 2^{-B}\exp(-\Delta)
 \quad\Longleftrightarrow\quad
 r^3 q^2 B\longrightarrow0
 \quad\Longleftrightarrow\quad
 k-k_*(r)\longrightarrow-\infty .
\end{equation}
If $k-k_*(r)=O(1)$, the ratio $p/(2^{-B}\exp(-\Delta))$ is between $1+\eta$ and $K$ for some $\eta>0$ and $K<\infty$ for all sufficiently large $r$. If $k-k_*(r)\to+\infty$, define
\[
  \mathcal E=\{(1,1)\}\cup\{(2,a):1\le a\le6\}.
\]
Along the indices with $(s,a)\in\mathcal E$ this ratio tends to zero, and along the remaining indices it tends to infinity, in each case if the index set is infinite.
\end{theorem}

Numerically $\theta_*\approx0.59449$ and $c_*\approx5.50851$. Corollary~\ref{cor:profile} gives the profile, including a rate of convergence at bounded offsets. The sign above the threshold matters even for facets. If $k=r-1$, the ratio tends to infinity on $s=0$ and to zero on $s=1,2$.

\subsection{The full cube and the deletion problem}\label{sec:related}
There is a direct precedent for the full-cube count. Let $S_b$ be the poset with $b$ incomparable elements below a single maximum. Replacing the maximum by a star identifies $P(Q_r)$ with $S_2^r$. In the notation of Sapozhenko \cite[pp.~125--126, Theorem 5]{sap89} this is the power of the two-level order with $\tau=2$. This literature also uses the language of fuzzy monotone functions \cite{sap87}. Theorem 5 gives a multiplicative asymptotic for the unrestricted count. The method of boundary functionals already involves central triples and pair corrections. See also Andreeva \cite[Chapter 2, especially Theorem 2.2.4]{andreeva} on powers of stars and their central ranks.

To make the overlap explicit, write $b_-=h+1$ and $b_+=2(m+1)$ for the degrees into rank $m$ in the full order. Put $e_- =2m$ and $e_+=h$ for the reverse degrees. Our single-site and pair terms in the full cube have the form
\begin{align*}
 W(Q_r)+\Psi(Q_r)
 &=\sum_{i=\pm1} n_{m+i}2^{-b_i}
     \left[1+2^{-b_i-1}\bigl(b_i(e_i-1)-1\bigr)\right]\\
 &\quad -n_{m-1}\binom{h+1}{2}2^{-b_--b_+},
\end{align*}
where $-1,+1$ index the two sides, abbreviated by $-,+$. Indeed each site has $b_i(e_i-1)$ partners on its side and a lower site has $\binom{h+1}2$ comparable upper sites. This displays the two one-sided contributions and the mixed subtraction of the star calculation. The unrestricted equivalent is already part of that theory. For $a=1$, the avoidance probability for antichains is simply $a_{r-1}/a_r$, so an equivalent in this special case already follows by taking a ratio.

The dual description uses partial Boolean functions ordered by extension. Carroll, Cooper and Tetali \cite[Theorem 1.6 and Definition 1.7]{cct} give the entropy bound $n_m\le\log a_r\le n_m(1+O((\log r)/r))$. For a vertex, the scale of the deletion cost is $qn_m$, too small to be recovered by subtracting estimates of this precision.

For $a\ge2$ the restricted order has $2^k(2^a-1)$ minimal elements, so it is no longer a power of $S_2$. Even deleting one vertex matters at a tie. If $s=2$ and $k=0$, the surviving ranks $m$ and $m+1$ have sizes $n_m-\rc$ and $n_m-2\rc$. Every surviving $m$-face extends to a surviving $(m+1)$-face, by keeping one mismatch fixed. Thus the expansion of the entire upper rank, relative to the size of its neighbourhood, is only $q/(1-q)$. Section~\ref{sec:deletion} transfers control of the tie from the full cube. We bound the change in the logarithm locally, determine when the pair correction is needed and quantify deviations from the central three ranks.

Connected sets and logarithmic expansions also appear in work of Jenssen and Perkins on independent sets in the hypercube graph \cite{jp}, Jenssen, Malekshahian and Park on the Boolean lattice \cite{jmp}, and Jenssen, Park and Sarantis on products of three-element chains \cite{jps}. In $S_2$ the two fixed bits are incomparable. We use a covering argument related to \cite[Section 4]{jps} and a deletion recursion related to the independent-set polynomial identity of Scott and Sokal \cite[Section 3.1]{ss}. We prove the forms we use.

Sections~\ref{sec:containers}--\ref{sec:completion} control all continuations beyond the adjacent ranks. Section~\ref{sec:full} computes the logarithm about a chosen centre and resolves equal central ranks in the full cube. Section~\ref{sec:deletion} transfers the centre choice by a finite coupling and proves the local estimates. Sections~\ref{sec:eval} and~\ref{sec:threshold} evaluate the corrections and locate the transition.

\section{A weighted covering estimate}\label{sec:containers}
In Sections~\ref{sec:containers}--\ref{sec:completion}, the letters $a,g$ refer to local cardinalities. The codimension will again be denoted by $a$ in Section~\ref{sec:deletion}. Let a finite bipartite graph have parts $X,Y$, neighbourhood map $N$, maximum degree at most $d$ and minimum degree at least $\delta d$ for fixed $\delta>0$. Suppose any two distinct vertices have at most one common neighbour. Suppose also that the minimum degree on $X$ is at least the maximum degree on $Y$. A subset of $X$ is called connected here when it is connected in the graph on $X$ joining points with a common neighbour. For $A\subseteq X$ put
\[
    G_A=N(A),\quad [A]=\{x\in X:N(x)\subseteq G_A\},\quad
    g=|G_A|,\quad a=|[A]|,\quad t=g-a .
\]

\begin{lemma}[Covering form of the graph container estimate]\label{lem:cover}
Fix $\beta>0$. For sufficiently large $d$ and integers $0\le a\le g$ satisfying $t\ge\beta g/d$ and $g\ge\beta d^4$, there exists a family $\mathcal S$ of subsets of $X$ covering every connected $A$ with these parameters, in the sense that $A\subseteq S$ for some $S\in\mathcal S$. Moreover,
\[
       \sum_{S\in\mathcal S}2^{|S|}
          \le |Y|\,2^{g-\gamma t/\log d},\qquad |S|\le g,
\]
where $\gamma>0$ depends only on $\delta,\beta$.
\end{lemma}
\begin{proof}
The construction adapts the two approximation steps in \cite[Section 4, Lemma 4.1 and Appendix B]{jps}. We bound the sum of the sizes of the power sets of the containers, so a separate weight can later be assigned to each subset. If the class is empty, the empty family suffices. Otherwise fix a connected $A$ in the class. Write $G=G_A$, $D=[A]$, $L=\log d$. The number of edges from $G$ to $X\setminus D$ is at most $dt$. In fact, for the maximum degree $b$ on $Y$, vertices of $D$ send at least $ba$ edges into $G$, which receives at most $bg$. Here $N(D)=G$ because $A\subseteq D$ and each point of $D$ has all its neighbours in $G$. The set $D$ is connected because every added point shares a neighbour with $A$.

\lead{First approximation.}
We specify a set $F_0\subseteq G$ such that $D\subseteq N(F_0)$ and $|G\setminus F_0|=O(t)$. Call a vertex $y\in G$ heavy if it has at least $\delta d/2$ neighbours in $D$. There are $O(t)$ nonheavy vertices of $G$, by the edge bound. Each heavy $y$ has at least $(\delta d/2)(\delta d-1)$ distinct other vertices in $G$ at distance two through $D$, by the common-neighbour hypothesis.

Sample $T\subseteq G$ independently at rate $K L/d^2$, for a sufficiently large constant $K$. There is a choice with
\[
       |T|=O(gL/d^2),\quad |N(T)\setminus D|=O(tL/d),
       \quad |\{y\text{ heavy}:y\notin N(N(T)\cap D)\}|=O(g/d^4).
\]
The first two expectations are bounded by $gKL/d^2$ and $dtKL/d^2$, respectively. For the third, the chance of missing a given heavy vertex is at most $\exp(-KL(\delta d/2)(\delta d-1)/d^2)\le d^{-5}$ for sufficiently large $K$. Markov's inequality, with a factor four on each expectation, gives simultaneous bounds.

Record all missed heavy vertices alongside $T$. To cover points of $D$ having no heavy neighbour, sample the nonheavy part of $G$ at rate $K L/d$ and add one neighbour for every remaining uncovered point of this type. The expected size of this second cover is $O(tL/d+g/d^4)$, since each such point has at least $\delta d$ neighbours and hence probability at most $\exp(-K\delta L)$ of requiring an extra choice. Fix a realization with size no larger than the expected size. Call the union of all recorded vertices $U$, retaining the identity of the original $T$. Then
\[
    |U|=O(tL/d),\qquad F_0=U\cup N(N(T)\cap D)
\]
has the desired properties. Indeed all heavy vertices belong to $F_0$, and the second cover handles every point of $D$ missed by the heavy vertices. Here $g/d^2=O(t/d)$ was used.

Every point of $D$ is at graph distance at most three from $U$, and every point of $U$ is adjacent to $D$. Hence $U$ is connected in the eighth power of the original graph. Indeed consecutive points of $D$ in its connected graph have distance at most two. Choosing representatives in $U$ within distance three gives jumps of length at most eight. Every unused point of $U$ is within distance four of the representative of an adjacent point of $D$. A connected set of size $v$ through a fixed root in a graph of maximum degree $\Delta$ has at most $\Delta^{2(v-1)}$ possibilities, by a traversal of a spanning tree. The eighth power has maximum degree $O(d^8)$. Summing the traversal bound through size $O(tL/d)$ and allowing at most $2^{|U|}$ choices for $T$ gives a logarithmic cost $O(tL^2/d)$ beyond the choice of a root. Consequently $U$, the subset $T$ and the exceptional list $N(T)\setminus D$ can be specified in at most
\[
                   |Y|\,2^{O(tL^2/d)}
\]
ways. For the list use a subset of size $O(tL/d)$ from the known set $N(T)$ of size $O(tL)$. In particular the exceptional list $E=N(T)\setminus D$ recovers $F_0=U\cup N(N(T)\setminus E)$ without knowledge of $D$.

\lead{Refinement.}
Set $\psi=\lfloor d/L^2\rfloor$. Starting from $F_0$, as long as some $x\in D$ has more than $\psi$ neighbours outside the current $F$, add $N(x)$ to $F$. This uses $O(t/\psi)$ choices from $N(F_0)$, and the set of choices suffices to reconstruct $F$. Let
\[
                         S_1=\{x:|N(x)\setminus F|\le\psi\}.
\]
It contains $D$. Each point in $S_1\setminus D$ sends at least $\delta d-\psi$ edges to $G$, so $|S_1\setminus D|\le dt/(\delta d-\psi)=O(t)$. Starting with $S_1$, whenever $y\notin G$ has more than $\psi$ neighbours in the current $S$, remove all its neighbours from $S$. Only points outside $D$ are removed. Each choice removes more than $\psi$ of them, so this uses $O(t/\psi)$ choices from $N(S_1)$. Again only the unordered set is needed. Add to $F$ all $y$ with more than $\psi$ neighbours in the final $S$. This preserves $F\subseteq G$ and $D\subseteq S$.

The first pool is determined by $F_0$ and the second by $F_0$ and the first choice set. Both pools have size $O(dg)$, since $|S_1|\le |D|+O(t)=O(g)$. Since $g/t=O(d)$, the elementary bound $\sum_{i\le l}\binom ni\le(en/l)^l$ for $1\le l\le n/2$ gives an additional factor $2^{O(tL^3/d)}$. Upper estimates on the pool and on $l$ may be rounded up and the pool padded. Now at most $O(t\psi)$ edges go from $S$ to $Y\setminus F$. For the part from $D$ use $|G\setminus F|=O(t)$ and at most $\psi$ neighbours in $S$ per remaining point. For the other part use $|S\setminus D|=O(t)$ and the defining condition of $S_1$. Thus
\[
                     |S|\le |F|+O(t/L^2)
\]
since $b|S|\le b|F|+O(t\psi)$ and $b\ge\delta d$.

\lead{Final choice.}
Fix a sufficiently small constant $\eta>0$. If $|S|\le g-\eta t/L$, retain $S$. Otherwise $|G\setminus F|\le2\eta t/L$ for large $d$. Specify these remaining points from $N(S)$, a pool of size at most $2dg$. This determines $G$ and hence $D$. Here $G=N(D)\subseteq N(S)$ and $|S|\le g+O(t/L^2)\le2g$. Applying the binomial bound with the cutoff rounded down, and using monotonicity of $z\log(en/z)$ for $0<z\le n$, bounds the binary logarithm of the number of choices by
\[
  (2\eta t/L)\log\!\left(\frac{e\,dgL}{\eta t}\right)\le t/2
\]
for large $d$, using $g/t\le d/\beta$ and, for example, $\eta=1/32$. Retain $D$ of size $g-t$ in this second case, discarding parameter-inconsistent records. The weighted cost per refined pair is at most $2^{g-\eta t/L}+2^{g-t/2}$. The preliminary logarithmic costs beyond the root factor are $O(tL^3/d)=o(t/L)$. Since $t\ge\beta^2d^3$, the saving also absorbs the constant factors. This proves the lemma.
\end{proof}

\section{Expansion between two ranks}\label{sec:geometry}
In each pair of successive ranks let $X$ be the rank farther from the chosen centre and $Y$ the nearer rank. We use the following orientations.
\begin{itemize}
\item Above the centre use $X=\LL_j$, $Y=\LL_{j-1}$, $j\ge m+1$, in the full cube.
\item Below the centre use $X=\LL_j$, $Y=\LL_{j+1}$, $0\le j\le m-1$, either in the full cube or retaining only faces avoiding $C$ in both ranks. For this last option assume $k\le r-2$.
\item For $s=2$ also allow the reverse orientation $X=\LL_m$, $Y=\LL_{m+1}$ of the tied pair in the full cube.
\end{itemize}
Adjacency is incidence. In the full graph the degrees $(d_X,d_Y)$ are $(2j,r-j+1)$ above and $(r-j,2j+2)$ below. After deletion in the second case each $y\in Y$ keeps all its neighbours. Each $x\in X$ loses at most one neighbour, since a face avoiding $C$ disagrees with a fixed coordinate of $C$, and freeing a single coordinate can remove all disagreements in at most one way. Distinct vertices in one rank have at most one common neighbour in the other, by intersection or by taking their smallest common face.

\begin{lemma}[Expansion]\label{lem:expand}
There is an absolute $c_0>0$ such that in these graphs
\begin{equation}\label{eq:sh}
             |N(W)|-|W|\ge c_0 |N(W)|/r,\qquad W\subseteq X,
\end{equation}
except that for the tied pair in either orientation we require $|W|\le |X|/2$. In all cases the minimum degree on $X$ is at least the maximum on $Y$.
\end{lemma}
\begin{proof}
When the degrees differ by at least one, in the indicated direction, degree counting suffices. For example $b|N(W)|\ge(b+1)|W|$ for $b$ the maximum degree on $Y$. Besides the tied pair, the only case needing attention is the deleted graph at $r=3m$ and $j=m-1$.

\lead{The closest rank after deletion.}
Recall that a mismatch is a position at which the two words have opposite fixed bits. Let $a_1$ count the points of $W$ with one mismatch and $a_2$ those with at least two. Their degrees are $2m$ and $2m+1$ respectively, and each point of $Y$ has degree $2m$. With $G=N(W)$, write $e_0$ for the number of edges from $G$ to $X\setminus W$. Thus
\[
              2m(|G|-|W|)=a_2+e_0.
\]
Let $G_1$ consist of the one-mismatch points of $G$. For $y\in G_1$ write $v_y$ for the number of its stars in positions fixed by $C$. There are exactly $v_y$ facets with two mismatches, obtained by fixing one of these stars oppositely to $C$. We claim $\sum_{G_1} v_y\ge a_1/2$.

Indeed, split the $a_1$ points according to whether they have any fixed coordinate agreeing with a fixed coordinate of $C$. Each point in the first group can free one such coordinate. Each $y\in G_1$ is obtained this way at most $v_y$ times. For the other group, every one of its $2m$ neighbours belongs to $G_1$ and has $v_y\ge1$, because $C$ fixes at least two coordinates and all but the mismatched one were free in those positions. Counting edges and using degree $2m$ shows that the sum is at least the size of this group too. Thus the sum is at least the larger of the two group sizes. Each point with two or more mismatches is incident with at most two points of $G_1$. Of the incidences counted by the sum at most $2a_2$ come from $W$, so $e_0\ge a_1/2-2a_2$. Therefore
\[
       a_2+e_0\ge \max\{a_2,a_1/2-a_2\}\ge |W|/5 .
\]
Thus $|G|-|W|\ge |G|/(10m+1)$, giving \eqref{eq:sh}. For a removed facet the two surviving ranks in this case have the same size, so \eqref{eq:sh} would fail for $W=X$. That case is handled separately in Section~\ref{sec:deletion}.

\lead{The two equal ranks.}
Now $r=3m+2$ and both ranks have size $N=n_m$ and degree $b=2m+2$. On $\LL_m$, consider the walk that frees a uniform fixed coordinate and then fixes a uniform star to a fair bit. Its transition matrix $K$ is symmetric. We show that its nonconstant eigenvalues are at most $1-1/(r-m)$.

Use Hamming distance on the words. It is the path metric of bit flips of cost one and swaps of a star and a fixed coordinate, with arbitrary new bit, of cost two. To see equality, pair the positions that must gain a star with those that must lose one, then flip any remaining differing bits. For a pair differing by a bit flip, make the same choices in the walk. Freeing the differing position coalesces the pair. For a swap, couple the two freeing choices by matching identical fixed positions and pairing the two exceptional positions. The exceptional choice coalesces the pair. Otherwise match the common stars and pair the two distinct stars when fixing, using the same bit. The final distance is at most two. In either case expected distance contracts by a factor at most $1-1/(r-m)$. By the path metric property this gives $\operatorname{Lip}(Kf)\le (1-1/(r-m))\operatorname{Lip}(f)$. Apply this to a nonconstant eigenfunction.

Let $M$ be the incidence matrix divided by $b$. The reverse walk has the same spectrum, since the two matrices $MM^\top$ and $M^\top M$ have eigenvalues equal to the squared singular values of the square matrix $M$. For $a=|W|>0$ and $g=|N(W)|$, Cauchy--Schwarz and the spectral estimate, with the unnormalized inner product, give
\[
 \frac{a^2}{g}
 \le\sum_{y\in N(W)}\left(\frac{|N(y)\cap W|}{b}\right)^2
 =\langle \ind_W,K\ind_W\rangle
 \le a-\frac{a(1-a/N)}{r-m}.
\]
Here $K$ denotes the two-step walk on the side containing $W$. The last inequality uses the projection of $\ind_W$ onto the constants, whose squared norm is $a^2/N$. Dividing by $a$ gives $g-a\ge (1-a/N)g/(r-m)$, as required in either orientation.
\end{proof}

\begin{lemma}[Small sets]\label{lem:small}
For some absolute $\xi>0$, whenever $1\le |A|\le r^4$ in the indicated graphs and $r$ is large, $|N(A)|\ge\xi r |A|$.
\end{lemma}
\begin{proof}
All degrees on $X$ are at least $r/2$. Suppose $|N(A)|<r|A|/1000$. In the graph induced by $A\cup N(A)$ iteratively discard vertices of current degree below $r/8$ on the left or below $30$ on the right. This removes at most $r|A|/8+30|N(A)|<r|A|/2$ edges, leaving a nonempty graph. Starting from a fixed remaining left vertex, take ten steps, changing a fresh coordinate at each step. Each already used coordinate forbids at most two neighbours. There are at least $r/10$ choices at each left step and at least one at every right step for large $r$. Each endpoint specifies the ten changed coordinates and their new values, so it is attained at most $10!$ times. This forces $|A|\ge(r/10)^5/10!>r^4$ eventually, a contradiction.
\end{proof}

\section{Counting choices beyond a rank}\label{sec:completion}
We give the details for ideals, including possible choices at all ranks beyond the first two. Orient the order away from the centre. Above it the chosen faces are present, ordered by inclusion. Below it the chosen faces are missing, ordered by reverse inclusion. In the latter direction continue all the way to the vertices. Take $Y$ as the starting rank, followed by $X$ and then all ranks farther out. For $R\subseteq Y$ let $Z_Y(R)$ count ideals in this oriented order with selected part in $Y$ contained in $R$. For $A\subseteq X$ let $C_X(A)$ count continuations from the rank $X$ onwards with selected part in $X$ \emph{exactly} $A$. Thus
\begin{equation}\label{eq:exact}
          \sum_{A\subseteq S} C_X(A)= Z_X(S).
\end{equation}
In the downward direction we also use the restricted order, again including rank zero. Every interval between two allowed faces consists of allowed faces. Thus adjacent incidences suffice to test the ideal property. In particular, if the selected set on $Y$ is exactly $T$, the selectable points of $X$ are exactly those with all their neighbours in $T$.

\begin{lemma}[Component formula]\label{lem:component}
For a nonempty connected $A\subseteq X$ set $w(A)=2^{-|N(A)|}C_X(A)$. Then
\begin{equation}\label{eq:poly}
       Z_Y(R)=2^{|R|}\sum_{\mathcal A}\prod_{A\in\mathcal A} w(A),
\end{equation}
where the sum includes the empty family and ranges over families of connected sets whose neighbourhoods are pairwise disjoint and contained in $R$.
\end{lemma}
\begin{proof}
A face farther out than $X$ forces a nonempty connected set in $X$. In the upward direction these are all $j$-subfaces of that face, where $j$ is the dimension in $X$. One can exchange star positions a pair at a time through adjacent $j$-faces sharing a $(j-1)$-face. A fixed bit that is free in the larger face can be changed by exchanging it temporarily with a star and exchanging back. Here $j\ge1$.

In the downward direction consider an allowed $l$-face $z$, $l<j$. Its forced $j$-faces correspond to freeing $j-l$ of its $r-l$ fixed coordinates. In the full cube the graph of single exchanges is connected and each exchange uses a common $(j+1)$-face. After deletion, at least one mismatch of $z$ must remain fixed. For each chosen mismatch, the family leaving it fixed is connected by the same exchanges, with allowed common neighbours since the chosen mismatch stays fixed throughout. Any two such families intersect since $j\le r-2$. Their union gives all the forced faces.

Consequently every farther selected face is assigned to the unique component of the selected part at $X$ that contains its forced set. If two selected faces are comparable their forced sets are nested, so they receive the same assignment. The part assigned to a component, together with the component itself, is therefore a continuation counted by $C_X$ for that component. Conversely the union of such continuations is an ideal on the ranks from $X$ onwards. These operations are inverse, giving the identity
\[
             C_X(S)=\prod_{A\text{ component of }S} C_X(A)
\]
also for $S=\varnothing$, when each side equals one. Once the part at $X$ is chosen, its neighbours at $Y$ are forced and the other permitted points at $Y$ are free. The neighbourhoods of distinct components are disjoint, giving \eqref{eq:poly}.
\end{proof}

\begin{proposition}[One-sided bound]\label{prop:tail}
For all sufficiently large $r$, put $\ep=2^{-r/100}$. Call every step of Section~\ref{sec:geometry} except the full tied central pair a strict step. For each strict step and every $R\subseteq Y$,
\begin{equation}\label{eq:budget}
                   2^{|R|}\le Z_Y(R)\le2^{(1+\ep)|R|}.
\end{equation}
For an interior step $r/6<j<2r/3$, call all connected sets admissible, except that in a tied step we admit only $|[A]|\le |X|/2$. For every $x\in X$ we have
\begin{equation}\label{eq:root}
     w(\{x\})=2^{-\deg(x)},\qquad
     \sum_{\substack{A\ni x\ {\rm admissible}\\ |A|\ge2}} w(A)
                       \le 2^{-\deg(x)-c r}
\end{equation}
for an absolute $c>0$. Moreover for every interior step and every such $x$,
\begin{equation}\label{eq:local}
 C_X(A)=1\quad (|A|<r/3),\qquad
 \sum_{\substack{A\ni x\ {\rm admissible}\\ |A|>r/14}} w(A)
                               =O(2^{-\kappa r^2})
\end{equation}
for some absolute $\kappa>0$. At a tied step we make no assertion of the form \eqref{eq:budget}.
\end{proposition}

\begin{proof}
Induct from the terminal rank inwards. A single rank has exactly $2^{|R|}$ choices, which is always a lower bound. Assume \eqref{eq:budget} already holds starting at $X$. In the fixed direction under consideration all steps beyond the current one are strict, even when the current step is tied. Thus the induction never requires a bound of the form \eqref{eq:budget} across a tie.

\lead{Remote steps.}
For $j\le r/6$ below, take $a_*=2(j+1)$ and $b_*=r-j-1$. For $j\ge2r/3$ above, take $a_*=r-j+1$ and $b_*=2j$. These bound degrees from above on $Y$ and from below on $X$. We have $a_*\ge1$, $b_*\ge r/2$, and $b_*-a_*\ge r/3$ for large $r$. For $T\subseteq R$ define $D(T)=\{x\in X:N(x)\subseteq T\}$. With a fair independent subset $T$ of $R$, the induction hypothesis gives
\[
  Z_Y(R)=\sum_{T\subseteq R}Z_X(D(T))
       \le 2^{|R|}\E\,2^{(1+\ep)|D(T)|}.
\]
Writing the integrand as a product over $x\in D(R)$ of factors $2^{(1+\ep)\ind_{\{N(x)\subseteq T\}}}$, we see that each input bit occurs in at most $a_*$ factors. By the equal-exponent case of Finner's inequality \cite{finner}, its logarithmic contribution is bounded by
\[
 \cLog \E\,2^{(1+\ep)|D(T)|}
 \le \frac{|D(R)|}{a_*}\cLog\bigl(1+2^{(1+\ep)a_*-b_*}\bigr)
 \le \ep |R|.
\]
For the last inequality use $b_*|D(R)|\le a_*|R|$ and the linear degree gap. For completeness, write $f_x$ for the factor indexed by $x$. Integrating one bit and applying H\"older with $a_*$ factors, padding with ones, replaces each affected $f_x$ by $(\E_{\rm bit} f_x^{a_*})^{1/a_*}$. The resulting factors involve only the remaining bits they originally used. Repetition gives $\E\prod_x f_x\le\prod_x(\E f_x^{a_*})^{1/a_*}$. Finally $\E f_x^{a_*}=1+(2^{(1+\ep)a_*}-1)2^{-\deg(x)}$, which gives the displayed estimate.

\lead{Interior steps, small components.}
All degrees in the two-rank graph are now between $r/4$ and $2r$ for large $r$, and the minimum on $X$ is at least $r/2$. We first prove \eqref{eq:root}. A singleton at $X$ permits only the empty continuation farther out. More precisely, every face of the next rank out has at least $r/3$ predecessors in $X$, by the same incidence formulas, even after deletion in the downward direction. Thus $C_X(A)=1$ for $|A|<r/3$.

There are at most $(2r)^{4(l-1)}$ connected $l$-sets through $x$ by a spanning tree traversal in the graph on $X$. For $2\le l\le r/10$, the common-neighbour bound gives
\[
      |N(A)|\ge\deg(x)+(l-1)r/2-\binom l2
                         \ge\deg(x)+2(l-1)r/5 .
\]
The geometric series with ratio $(2r)^4 2^{-2r/5}$ gives the bound $2^{-\deg(x)-\Omega(r)}$. Already for $r/14<l\le r/10$ the contribution is $2^{-\Omega(r^2)}$. For $r/10<l\le r^4$, use $C_X(A)\le Z_X(A)\le2^{(1+\ep)l}$ and Lemma~\ref{lem:small}. The total rooted weight in this range is bounded by
\[
     \sum_{r/10<l\le r^4}(2r)^{4(l-1)}
                        2^{(1+\ep)l-\xi r l}=2^{-\Omega(r^2)}.
\]

\lead{Interior steps, large components.}
For each admissible component of size greater than $r^4$ put $a=|[A]|$, $g=|N(A)|$. We have $N([A])=N(A)$. Lemma~\ref{lem:expand} applied to $[A]$ gives $t=g-a\ge c_0g/r$. Thus $g\ge a>r^4$. Lemma~\ref{lem:cover} applies with $d=2r$ and $\delta=1/8$ and $\beta=\min\{1/16,c_0\}$, since $\beta d^4\le r^4$ and $\beta/d\le c_0/r$. For fixed $a,g$, using \eqref{eq:exact} and then the induction hypothesis gives
\begin{align*}
 \sum_{A}2^{-g} C_X(A)
    &\le 2^{-g}\sum_{S\in\mathcal S} Z_X(S)
     \le 2^{-g+\ep g}\sum_{S\in\mathcal S}2^{|S|}\\
    &\le |Y|\,2^{\ep g-\gamma t/\log(2r)} .
\end{align*}
The sum here can include all such components, with no specified root. The saving is $\Omega(g/(r\log r))$, and $\ep g=o(g/(r\log r))$. There are at most $3^{2r}$ pairs $(a,g)$ and $|Y|\le3^r$. More generally, uniformly for $v\ge r^4$ the same sum over all parameters gives
\begin{equation}\label{eq:huge}
  \sum_{\substack{A\ {\rm admissible}\\ |A|>v}}w(A)
             \le 2^{-\Omega(v/(r\log r))},
\end{equation}
since $g\ge |A|>v$ and $v/(r\log r)\gg r$. Taking $v=r^4$ completes both \eqref{eq:root} and \eqref{eq:local}. It is essential in this step to sum continuations over the covering set using \eqref{eq:exact}. The induction controls a sum over all possible first sets in $S$. This avoids any assumption on how evenly the continuations are distributed among those sets.

\lead{Closing the induction.}
At a strict interior step every component is admissible. Dropping compatibility in \eqref{eq:poly} bounds the normalized sum by the exponential of the sum of weights. Each component with neighbourhood in $R$ touches a point of $R$. Charging through the at most $2r$ neighbours of each such point, \eqref{eq:root} bounds the sum by $|R|\,2r\cdot 2^{-r/2}(1+2^{-cr})\le(\ln2)\ep |R|$. This proves \eqref{eq:budget} and completes the induction. For a tied step we use only the estimates for admissible components just proved.
\end{proof}

\section{Counting near a central rank}\label{sec:full}
We first allow arbitrary vertex sets. For the full cube take $l=m$, or $l=m+1$ when $s=2$. For the deleted cube take $l=m$ and assume $k\le r-2$. In this section $Y$, $X_-$, $X_+$, $W$, $\Psi$, $F$ and $c_j$ refer to the current choice of $l$ and $V$. We add a subscript $l$ to $W,\Psi$ when comparing centres. The positive constants in bounds of the form $O(2^{-\kappa r^2})$ may decrease from one occurrence to the next.

\subsection{The exceptional faces}
An ideal determines two sets of exceptional faces, the absent faces on $X_-$ and the present faces on $X_+$. Split each set into connected components using its neighbours on $Y$. By Lemma~\ref{lem:component}, each component $A$ has weight
\[
           w(A)=2^{-|N(A)|}C_{X_\pm}(A),
\]
with its own orientation. Components on the same side are compatible if their neighbourhoods on $Y$ are disjoint. The same condition across the two sides is necessary because one side forces absence and the other forces presence. It is also sufficient. Any comparable lower and upper faces have an intermediate face on $Y$ and every such intermediate face is allowed when the upper face is allowed. Thus a conflict across the two outer parts would already be detected on $Y$.

In the deleted cube every allowed upper face retains all its subfaces. Moreover, a farther upper face meeting $C$ has an $(m+1)$-subface meeting $C$, obtained by taking a subface through a common vertex. Hence for a set of allowed upper faces the full and restricted continuation counts agree. On the upper side we use the full graph and its full closure to test admissibility. The connected components there are unchanged and \eqref{eq:local} still applies since we have only removed terms. Below the centre we use the restricted graph.

Call an ideal \emph{good at $l$} if every component on each side is admissible in the sense of Proposition~\ref{prop:tail}. Only a tied step imposes a restriction. Let $G_l(V)$ count these ideals in $P(V)$, without prescribing their vertex sets. Then
\begin{equation}\label{eq:part}
 G_l(V)=2^{|Y|}\Zed,\qquad
 \Zed=\sum_{\mathcal A}\prod_{A\in\mathcal A}w(A),
\end{equation}
where $\mathcal A$ ranges over compatible families of admissible components on the two sides. Indeed each such family and its continuations force consistent choices on $Y$ and leave every other point of $Y$ free.

\subsection{A deletion recursion for the logarithm}
Make a graph $\Gamma$ on the sites $X=X_-\cup X_+$, joining two distinct sites when their neighbourhoods on $Y$ intersect. Each closed neighbourhood in $\Gamma$ has size at most $D=10r^2$, by counting two-step paths through $Y$. Write $\Gamma[A]$ for the union of the closed neighbourhoods of the members of $A$.

For $S\subseteq X$ and an integer $b\ge1$, let $P_{S,b}(z)$ be the sum in \eqref{eq:F} restricted to subsets of $S$ whose connected components in $\Gamma$ have size at most $b$. Every component of a contributing subset lies on one side. Its weight is $2^{-|N(A)|}z^{|A|}$. In particular $P_{X,b}$ and $F_V$ agree through degree $b$, and their formal logarithms agree to the same order. For $S\subseteq X$ write $c_j(S;l)$ for the coefficient of degree $j$ in the logarithm for subsets of $S$ with no size restriction, keeping the ambient $Y$ fixed. Thus $c_j(X;l)=c_j(V)$.

\begin{lemma}[Local coefficient bound]\label{lem:series}
Let $1\le b\le r/10$ and put
\[
           R_b=\bigl(64Dq\,2^{(b-1)/2}\bigr)^{-1}.
\]
For $S'\subseteq S\subseteq X$,
\begin{align}
  |c_j(S;l)-c_j(S';l)|&\le
       \frac{|S\setminus S'|}{D}(64Dq)^j\,2^{\binom j2}
                 \qquad(1\le j\le b),\label{eq:coeff}\\
  \left|\ln P_{S,b}(1)-\sum_{j=1}^b c_j(S;l)\right|
     &\le \frac{|S|}{D}R_b^{-(b+1)} \label{eq:trunc}
\end{align}
for all sufficiently large $r$.
\end{lemma}
\begin{proof}
For a formal power series $f=\sum f_j z^j$ use $\norm f_R=\sum_j |f_j|R^j$ with $R=R_b$. This norm is submultiplicative by convolution. For a series $u$ with constant term zero and norm less than one, the geometric and logarithmic series give
\[
 \norm{(1+u)^{-1}}_R\le\frac{1}{1-\norm u_R},\qquad
 \norm{\ln(1+u)}_R\le\frac{\norm u_R}{1-\norm u_R}.
\]
In this proof write $P_S=P_{S,b}$. We claim that, for $x\in S$,
\begin{equation}\label{eq:smallratio}
          \norm{P_S/P_{S\setminus\{x\}}-1}_R\le\frac1{2D}.
\end{equation}
All denominators have constant term one. Split the choices according to the component containing $x$, obtaining
\[
 P_S=P_{S\setminus\{x\}}+
       \sum_{\substack{x\in A\subseteq S\\ |A|\le b}}
         2^{-|N(A)|}z^{|A|}P_{S\setminus\Gamma[A]},
\]
where $A$ is connected and lies on one side. Indeed the remaining components may use exactly the sites outside $\Gamma[A]$.

Induct on $|S|$, starting from $P_\varnothing=1$. After division by $P_{S\setminus\{x\}}$ the ratio multiplying the term of a component of size $i$ is a product of at most $Di$ inverse single-site ratios in smaller sets. Delete the other sites of $\Gamma[A]\cap S$ successively to see this. Its norm is at most $(1-1/(2D))^{-Di}\le\mathrm e^i$. Every site has at least $h$ neighbours on $Y$, including in the reverse orientation of a tie. Distinct same-side sites have at most one common neighbour. Thus
\[
       |N(A)|\ge ih-\binom i2,\qquad
       2^{-|N(A)|}\le(q\,2^{(b-1)/2})^i.
\]
There are at most $(4D)^{i-1}$ connected $i$-sets through $x$. A rooted ordered spanning tree can be encoded by a sequence of $2(i-1)$ forward and backward steps and at most $D$ choices for each forward step. The left side of \eqref{eq:smallratio} is therefore at most
\[
        \sum_{i\ge1}(4D)^{i-1}
         \bigl(\mathrm e R q\,2^{(b-1)/2}\bigr)^i
        =\frac{\mathrm e}{64D(1-\mathrm e/16)}\le\frac{1}{2D}.
\]
This closes the induction. In particular every single-site logarithmic difference has norm at most $1/D$. Telescoping along deletions gives
\[
                \norm{\ln P_S-\ln P_{S'}}_R\le |S\setminus S'|/D .
\]
Here additivity of the formal logarithm follows by differentiating and comparing constant terms. For degree $j$ apply this bound with cutoff $j$ and radius $R_j$ to obtain \eqref{eq:coeff}. For \eqref{eq:trunc} take $S'=\varnothing$ and keep cutoff $b$. Since $R_b>1$, the series converges absolutely at $1$. Each single-site logarithm there equals the ordinary real logarithm of the ratio by \eqref{eq:smallratio}. The norm bound on the terms of degrees greater than $b$ gives \eqref{eq:trunc}.
\end{proof}

\subsection{Truncation and the first two coefficients}
\begin{proposition}\label{prop:good}
Uniformly for the choices of $V$ and $l$ above and integers $r/14\le J\le r/10$,
\begin{equation}\label{eq:good}
 \ln G_l(V)=(\ln 2)|Y|+\sum_{j=1}^J c_j(V)+O(2^{-\kappa r^2}) .
\end{equation}
Moreover $c_1(V)=W(V)$ and $c_2(V)=\Psi(V)$.
\end{proposition}
\begin{proof}
For a tied step, regularity gives $|[A]|\le|N(A)|\le 2r|A|$. Therefore all components of size at most $J$ are admissible, since the rank size grows exponentially. By \eqref{eq:local} these components have exactly one continuation. The sum in \eqref{eq:part} restricted to such components is precisely $P_{X,J}(1)$. Reinserting a component of weight $w$ increases a positive partition sum by a factor at most $1+w$, since the families compatible with it form a subfamily of the preceding choices. Thus
\[
  0\le \ln\Zed-\ln P_{X,J}(1)
       \le \sum_{\substack{A\ {\rm admissible}\\ |A|>J}}w(A)
       \le |X|\,O(2^{-\kappa r^2})=O(2^{-\kappa' r^2})
\]
by \eqref{eq:local} and $|X|\le2n_m$. Now $\log R_J=h-(J-1)/2-\log(64D)\ge r/2$ for large $r$. Hence \eqref{eq:trunc} has error $O(2^{-\kappa''r^2})$, proving \eqref{eq:good}.

For the first two coefficients write $F_V=1+f_1z+f_2z^2+\cdots$. Directly $f_1=W$. In $f_2$ a disjoint pair of neighbourhoods gives $w_xw_y$. A same-side pair with intersecting neighbourhoods contributes $2w_xw_y$ since it shares exactly one neighbour. An opposite-side pair with intersecting neighbourhoods contributes zero. Subtracting $f_1^2/2$ removes one copy of $w_xw_y$ for every unordered pair and subtracts $\tfrac12\sum_xw_x^2$. This gives exactly \eqref{eq:psi}.
\end{proof}

For later use put $E_j=(64Dq)^j2^{\binom j2}$. Its successive ratio $64Dq\,2^j$ is at most $1/2$ up to $j=J$ for large $r$. By \eqref{eq:coeff} with $S'=\varnothing$, for any fixed $t\ge1$ we have
\begin{equation}\label{eq:tailcoef}
 \sum_{j=t+1}^{J}|c_j(V)|\le \frac{2|X|}{D}E_{t+1}
                   =O_t(n_m r^{2t}q^{t+1}).
\end{equation}

\subsection{Choosing the centre of the full cube}
For a full cube the first correction is
\[
 W_l(Q_r)=n_{l-1}2^{-(r-l+1)}+n_{l+1}2^{-2(l+1)}.
\]
By \eqref{eq:tailcoef} with $t=1$, all terms after the first correction through degree $J$ together are $O(r^2 q^2 n_m)=o(\rc)$.

\begin{proposition}\label{prop:full}
Formula \eqref{eq:good} with $l=m$ holds with $a_r$ in place of $G_m(Q_r)$ for any $r/14\le J\le r/10$. If $s=2$, the fraction of these ideals which fail to be good at $m$ is at most $\exp(-\rc/5)$ for sufficiently large $r$.
\end{proposition}
\begin{proof}
For $s=0,1$ all ideals are good at $m$. Suppose $s=2$ and set $N=n_m=n_{m+1}$. In the tied graph let $A=I\cap\LL_{m+1}$ and $D=\LL_m\setminus I$. There is no edge between $A$ and $D$. There is also no edge between $[A]$ and $[D]$. Indeed an endpoint in $[D]$ of such an edge would belong to $N(A)$, and one of its neighbours in $A$ would have to belong to $N(D)$. This contradicts the first observation. Regularity gives $|N([A])|\ge|[A]|$ and hence
\[
                         |[A]|+|[D]|\le N .
\]
The closure is monotone under inclusion by its definition. If one component of $A$ has closure larger than $N/2$, so does $A$. Then $|[D]|<N/2$ and all components of $D$ are admissible. Every ideal failing to be good at $m$ is therefore good at $m+1$.

The two counts of good ideals have the same term $(\ln 2)N$. Substitution of $N=2^{2m+2}\rc$ gives
\begin{equation}\label{eq:gap}
 \frac{W_m(Q_r)-W_{m+1}(Q_r)}{\rc}
       =\frac{m}{2m+3}-\frac{2m+1}{4(2m+4)}
                   \longrightarrow \frac14 .
\end{equation}
In fact the two terms from the tied ranks are each $N2^{-(2m+2)}$, so they cancel. Proposition~\ref{prop:good} gives
\[
 \frac{G_{m+1}(Q_r)}{G_m(Q_r)}
          =\exp\bigl(-(\tfrac14+o(1))\rc\bigr).
\]
Thus $G_m(Q_r)\le a_r\le G_m(Q_r)+G_{m+1}(Q_r)$ proves both assertions, since $\exp(-\rc/5)=O(2^{-\kappa r^2})$. There is no need to assume that the two classes of good ideals are disjoint.
\end{proof}

\section{The restricted poset and the local error}\label{sec:deletion}
We first transfer the dominance of the lower centre to the restricted order. The proof uses only a finite coupling of uniform ideals.

\subsection{Downsets and the tied pair}
\begin{lemma}[Monotonicity under restriction]\label{lem:coupling}
Let $S$ be a downset of a finite poset $P$. There is a coupling of a uniform ideal of $S$ and a uniform ideal of $P$ in which the former is contained in the latter.
\end{lemma}
\begin{proof}
Take independent uniform ideals $I$ of $S$ and $J$ of $P$. Regard $I$ as an ideal of $P$, which is possible since $S$ is a downset. In the comparability graph on $I\triangle J$ each component is contained in $I\setminus J$ or in $J\setminus I$. Indeed points in the two different parts cannot be comparable.

Exchange the memberships of all components entirely contained in $S$, leaving the intersection and the other components fixed. Both new sets $I',J'$ are ideals. To see this, any predecessor of a point in a component belongs either to the common intersection or to that same component. Also $I'\subseteq S$. The operation is an involution on the product of the two ideal spaces since the symmetric difference and its components are unchanged. Thus $(I',J')$ is uniform on that product. Every component in $I\setminus J$ was exchanged, so $I\subseteq J'$. The desired coupling is $(I,J')$.
\end{proof}

\begin{proposition}[Transfer of the centre]\label{prop:bad}
Suppose $s=2$ and $a=r-k\ge2$. The fraction of ideals counted by $a_{r,k}$ that fail to be good at $m$ is at most the corresponding fraction in the full cube, and hence at most $\exp(-\rc/5)$ for sufficiently large $r$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:coupling} with $P$ the nonempty faces of the full cube and $S$ those disjoint from $C$. The latter form a downset. The uniform laws on ideals of $P$ and $S$ give the counts $a_r$ and $a_{r,k}$.

Failure at $m$ means that the present $(m+1)$-faces have a component whose \emph{full} closure has size greater than $n_m/2$. This event is increasing. Adding faces can merge components but the original component remains inside one new component, and $A\subseteq A'$ implies $[A]\subseteq[A']$. The event evaluated on the smaller ideal agrees with the full-graph test because the allowed upper faces have exactly the same neighbours in both graphs. The inclusion coupling therefore proves the comparison. Apply Proposition~\ref{prop:full}.
\end{proof}

\subsection{Prescribing all vertices}
\begin{lemma}\label{lem:vertices}
For $V=Q_r$ or $V=V_C$ one has, uniformly,
\[
               A(V)/U(V)=1+2^{-\Omega(\rc/(r\log r))}.
\]
\end{lemma}
\begin{proof}
Work first in dimension $r$ with centre $m$, excluding a deleted facet. If a vertex is missing, every allowed $(m-1)$-face containing it is missing. There are at least $\binom{r-1}{m-1}$ such faces, since in the deleted case we can keep one mismatch fixed. They form a connected set by the downward argument of Lemma~\ref{lem:component}. Thus a lower component has size at least $(m/r)\rc$. This step is strict and the estimate \eqref{eq:huge} below the centre applies. In the probability law obtained by normalizing \eqref{eq:part}, the probability of a given component is at most its weight, by removing it. Consequently the missing-vertex probability among good ideals is $2^{-\Omega(\rc/(r\log r))}$. The exceptional proportion outside this class is zero or at most $\exp(-\rc/5)$ by Propositions~\ref{prop:full} and~\ref{prop:bad}. Taking the reciprocal of the probability of containing all vertices proves the estimate. For a deleted facet apply the same bound in dimension $r-1$, using $R_{r-1}\ge (m/r)R_r$.
\end{proof}

\subsection{Proof of the expansion}
\begin{proof}[Proof of Theorem~\ref{th:counts}]
First take $J=\lfloor r/12\rfloor$. For $A(Q_r)$ use Proposition~\ref{prop:full}. For $A(V_C)$ with $a\ge2$, all ideals are good at $m$ unless $s=2$. In that case Proposition~\ref{prop:bad} bounds the exceptional proportion by $\exp(-\rc/5)$. Since $\rc$ grows exponentially, the logarithmic error in replacing either count by its good part is $O(2^{-\kappa r^2})$. Proposition~\ref{prop:good} thus proves the expansion through $J$. When $a=1$, apply the full-cube result in dimension $r-1$. The same $J$ lies between $(r-1)/14$ and $(r-1)/10$ for large $r$. Lemma~\ref{lem:vertices} gives the expansion for $U(V)$ as well. Subtracting these expansions proves the assertion through $J$ for both ratios.

For fixed $t$, \eqref{eq:tailcoef} proves \eqref{eq:enum}. The same estimate in dimension $r-1$ applies to a deleted facet, since its largest rank has size at most $n_m$ and its value of $q$ is at most $2q$. For that case $B\ge n_m/2$, so subtraction already gives \eqref{eq:localcost}.

Now suppose $a\ge2$. Mark the sites as in Lemma~\ref{lem:boundary}. Write $S_0$ for the common set of unmarked sites. Its polynomial from \eqref{eq:F}, restricted to $S\subseteq S_0$, is identical in the two models. All neighbourhoods of its sites consist solely of allowed central faces and are unchanged by deletion. In each model at most $O(aB)$ sites lie outside $S_0$. Apply \eqref{eq:coeff} from the complete set of sites down to $S_0$ in each model. Subtracting the common coefficients gives
\[
           |\delta_j|\le O(aB) E_j/D,\qquad 1\le j\le J.
\]
The ratio estimate following Proposition~\ref{prop:good} yields
\[
       \sum_{j=t+1}^J |\delta_j|=O_t(a B r^{2t}q^{t+1}).
\]
The residual $O(2^{-\kappa r^2})$ is smaller for every fixed $t$, since $aB\ge1$ and $q\ge2^{-r}$. This proves \eqref{eq:localcost}. The identities for $c_1,c_2$ were established in Proposition~\ref{prop:good}.
\end{proof}

\subsection{The probability of leaving the three ranks}\label{sec:outside}
We now estimate a geometric event, independently of the order at which the logarithm in Theorem~\ref{th:counts} is truncated. Work in dimension $d=r$ except after deleting a facet, when we use the remaining full cube of dimension $d=r-1$. Put $l=\lfloor d/3\rfloor$ and $h'=d-l$. We may take $d$ large enough that $l\ge3$.

Let $\mathcal D$ be the set of allowed faces of dimensions $l-2$ and $l+2$. For $z\in\mathcal D$ let $E_z$ be the event that $z$ is absent if it lies below the centre, or present if it lies above. Write $A_z$ for the faces incident with $z$ in the rank \emph{between} $z$ and the centre. Set
\[
 b(z)=|N(A_z)|,\qquad \Lambda(V)=\sum_{z\in\mathcal D}2^{-b(z)},
 \qquad K=\sum_{z\in\mathcal D}\ind_{E_z}.
\]

\begin{theorem}[First deviation]\label{th:deviation}
Let $V=Q_r$ or $V=V_C$ and take a uniform ideal of $P(V)$, either without a vertex constraint or with every vertex of $V$ required. Then
\begin{equation}\label{eq:deviation}
 \pr(K\ge1)=\Lambda(V)\bigl(1+O(r^3q)\bigr)=2^{-2r^2/9+O(r)} .
\end{equation}
Moreover $\pr(K=1\mid K\ge1)=1-O(r^3q)$. For $T=A,U$,
\[
    \frac{T(V)}{2^{M(V)} F_V(1)}=1+\Lambda(V)\bigl(1+O(r^3 q)\bigr).
\]
\end{theorem}
\begin{proof}
\lead{The forced faces.}
All the faces in $A_z$ must be exceptional sites on $E_z$, by the ideal property. They form a connected set by Lemma~\ref{lem:component}. The set $N(A_z)$ consists of precisely the allowed central faces comparable with $z$, since the intervals between allowed faces are intact. For upper $z$ we have $|A_z|=2(l+2)$ and $b(z)=4\binom{l+2}2$. For lower $z$ there are $h'+2$ fixed positions. Freeing one or two gives respectively the sites or the central faces we need. Thus $|A_z|=h'+2$ and $b(z)=\binom{h'+2}2$ in a full cube. In a restricted order with $a\ge2$ the numbers to subtract from these two counts are
\[
\begin{array}{c|ccc}
\text{mismatches of }z & 1 & 2 & \ge3\\ \hline
\text{sites lost} & 1 & 0 & 0\\
\text{central faces lost} & h'+1 & 1 & 0 .
\end{array}
\]
Indeed a choice is lost exactly when it frees all mismatches. Hence $b(z)=2r^2/9+O(r)$ uniformly. The set $\mathcal D$ has at most $3^r$ members and is nonempty for large $r$, since the allowed region contains a full facet. This gives the asserted scale for $\Lambda$.

\lead{Reduction to a single face.}
Let $\pr_G$ be the uniform law on ideals good at $l$, with no vertex constraint. By Propositions~\ref{prop:full} and~\ref{prop:bad}, and Lemma~\ref{lem:vertices}, the probability of any event under either law in the theorem differs from its probability under $\pr_G$ by at most
\[
  \exp(-R_d/5)+2^{-\Omega(R_d/(d\log d))}
      =o\bigl(r^3q\,2^{-b(z)}\bigr)
\]
uniformly in $z$. Here $R_d=\binom dl$ grows exponentially in $d$, and conditioning on an event of probability $1-\eta$ changes any probability by at most $\eta$. We shall prove
\[
  (1-O(r^3q))2^{-b(z)}
  \le \pr_G(E_z,\ K=1)\le\pr_G(E_z)
  \le (1+O(r^3q))2^{-b(z)} .
\]
Throughout the proof, $2^{-h'}\le2q$.

In \eqref{eq:part} the sites $A_z$ lie in a unique component $A$ on their side when $E_z$ occurs. Let $C^z(A)$ count continuations of $A$ selecting $z$, and let $\Zed(A)$ be the sum over compatible families in \eqref{eq:part} whose sites avoid $\Gamma[A]$. Removing the component and then reinserting it gives the exact identity
\[
 \pr_G(E_z)=
   \sum_{A\supseteq A_z} 2^{-|N(A)|}C^z(A)
       \frac{\Zed(A)}{\Zed},
\]
where the sum is over admissible connected sets on this side. The quotient is at most one. This identity uses the factorization of continuations in Lemma~\ref{lem:component} and the disjointness of the forced central sets. It requires no independence between sites.

For $z'\ne z$ on the same rank, $A_{z'}$ and $A_z$ share at most one site by the common-neighbour property. Thus $|A_{z'}\setminus A_z|\ge d/3$ for large $d$. Any selection farther out forces at least two faces at the rank of $z$. Indeed a face one step farther out has $2(l+3)$ facets above the centre or at least $h'+2$ allowed immediate cofaces below it. A more distant selection first forces such a face. All these forced selections belong to the same component by Lemma~\ref{lem:component}. Consequently $C^z(A)=1$ whenever $|A\setminus A_z|\le d/10$, since selecting just $z$ beyond the sites of $A$ is possible.

\lead{Lower bound and uniqueness.}
The set $A_z$ is admissible even at a tie, since $|[A_z]|\le 2d|A_z|=O(d^2)$ in the full tied graph. In the summand $A=A_z$ restrict the remaining family to components of size at most $J_d=\lfloor d/12\rfloor$. Such components have no selection beyond the adjacent rank by \eqref{eq:local}. The fraction of the original partition sum retained for this remaining family is at least
\[
 1-\sum_{x\in\Gamma[A_z]}\ \sum_{A'\ni x}w(A')
   -\sum_{|A'|>J_d}w(A')=1-O(r^3q),
\]
with both sums over admissible components. Indeed deletion bounds the probability of each component by its weight. The first loss is $O(r^3 q)$ by \eqref{eq:root}, since $|\Gamma[A_z]|=O(r^3)$ and all sites have degree at least $h'$. The second is $O(2^{-\kappa d^2})$ by summing \eqref{eq:local} over at most $3^d$ sites, reducing $\kappa$ if needed. Multiplying the retained fraction by $2^{-b(z)}$ gives the lower bound for $E_z$ with $K=1$.

\lead{Upper bound.}
Write $L=A\setminus A_z$ and $i=|L|$. A site in $L$ has at most one central neighbour in $N(A_z)$. Above the centre, its intersection with $z$ is empty or has dimension at most $l$, since it is not contained in $z$. Below the centre, the smallest face containing both has dimension at least $l$, since this site does not contain $z$. It follows that
\begin{equation}\label{eq:extra}
       |N(A)|\ge b(z)+|N(L)|-i .
\end{equation}
Contracting $A_z$ to one vertex in the graph on its side gives maximum degree $O(r^3)$. The rooted tree count of Lemma~\ref{lem:series} gives at most $(C r^3)^i$ possible extensions for an absolute $C$.

Divide the contribution by $2^{-b(z)}$. The term $i=0$ is at most one. For $1\le i\le d/10$ use $C^z(A)=1$ and $|N(L)|\ge i h'-\binom i2$. By \eqref{eq:extra} the extra terms in this range sum to at most
\[
       \sum_{1\le i\le d/10}(C r^3)^i
                         2^{-i h'+\binom i2+i}=O(r^3q),
\]
since successive terms have ratio at most $2Cr^3\,2^{-h'+d/10}=o(1)$.

For $i>d/10$ with $|A|\le d^4$, apply Lemma~\ref{lem:small} to $L$. By \eqref{eq:budget} on the next, strict outward step, $C^z(A)\le C_{X_\pm}(A)\le Z_{X_\pm}(A)\le 2^{(1+2^{-d/100})|A|}$. On the upper side one may use the full order as explained in Section~\ref{sec:full}. Since $|A_z|=O(d)$, the normalized contribution is at most
\[
    \sum_{i>d/10}(Cr^3)^i 2^{-\xi d i+i+O(d+i)}
                      =2^{-\Omega(d^2)}.
\]
For $|A|>d^4$, \eqref{eq:huge} bounds the entire sum of unnormalized component weights by $2^{-\Omega(d^3/\log d)}$, negligible even after division by $2^{-b(z)}$. This proves the claimed upper bound.

\lead{Summation.}
Transfer the bounds to either law and sum over $z$. Since
\[
 \sum_z\pr(E_z,\ K=1)=\pr(K=1)\le\pr(K\ge1)\le\sum_z\pr(E_z),
\]
we obtain both probability assertions. An ideal with $K=0$ has no farther deviations and contains every vertex. Conversely every consistent choice on the three ranks extends uniquely to such an ideal by filling all ranks below them and leaving all ranks above them empty. Its count is therefore $2^{M(V)}F_V(1)$ under either convention. Taking the reciprocal of $\pr(K=0)$ and using $\Lambda(V)=o(r^3q)$ proves the last formula.
\end{proof}

\section{Evaluating the corrections}\label{sec:eval}
\subsection{Binomial sums}
We give explicit sums for \eqref{eq:w} and \eqref{eq:psi}. For a removed facet one can always use the full-cube formulas in dimension $r-1$, recomputing $m,h,\alpha,\beta$ in that dimension. When $s=0$ this change of centre is essential. The two possible first corrections for the smaller cube differ by $(1/4+o(1))R_{r-1}$ by \eqref{eq:gap}. In every other case let $N_j$ be the size of the allowed rank $j$. For a full cube set $N_j=n_j$ and $H=0$. After deletion with centre still at $m$, set $N_j=n_j-b_j$ and use $H$ from Section~\ref{sec:smallface}. Then
\begin{align*}
 W(V)&=\alpha(N_{m-1}+H)+\beta N_{m+1},\\
 S_2(V):=\sum_xw_x^2&=\alpha^2(N_{m-1}+3H)+\beta^2 N_{m+1}.
\end{align*}
Indeed $H$ lower sites have weight $2\alpha$, the remaining lower sites have weight $\alpha$ and every upper site has weight $\beta$.

For $y\in Y$ let $e$ be the indicator that it has exactly one mismatch and let $t$ count its stars in positions fixed by $C$. Set $e=t=0$ in the full cube. The number of facets of weight $2\alpha$ is $T=e(2m-t)$. With one mismatch, fixing any of the $t$ stars oppositely to $C$ creates a second mismatch, while the other $2m-t$ choices retain just one. There are $h-e$ allowed upper neighbours. Thus the sums of weights below and above $y$ are
\[
 L=\alpha(2m+T),\qquad U=\beta(h-e).
\]
Define
\[
 f(e,t)=\tfrac12\bigl(L^2-\alpha^2(2m+3T)+U^2-\beta^2(h-e)-LU\bigr).
\]
Subtracting the sum of individual squares from the square of each sum and dividing by two counts the weighted same-side pairs through $y$. Each such pair has exactly one common central face. Each opposite-side pair with a common neighbour has exactly two, since its endpoints are comparable and their dimensions differ by two. Both intermediate faces lie in the allowed upper face. This accounts for the coefficient $-1/2$ of $LU$.

In the full cube, $\Psi(Q_r)=n_m f(0,0)-S_2(Q_r)/2$. For the deleted cube with centre still at $m$,
\begin{equation}\label{eq:closed}
 \Psi(V_C)= N_m f(0,0)-\tfrac12 S_2(V_C)+
       \sum_{t=\max(0,m-k)}^{\min(m,a-1)}
          M_t\bigl(f(1,t)-f(0,0)\bigr),
\end{equation}
where
\[
                M_t=a\binom{a-1}{t}\binom{k}{m-t}2^{k-m+t}.
\]
To count the $M_t$ central faces with one mismatch, choose its position, the stars in each group of coordinates and the bits in the remaining free positions of $C$. All other allowed central faces contribute $f(0,0)$. Thus the full expression in Theorem~\ref{th:deletion} can be evaluated without enumerating the faces of the cube.

\subsection{The third coefficient and sharpness of the remainder}\label{sec:third}
Here we determine the first omitted term of \eqref{eq:main} for facets. We first give an identity for either three-rank polynomial. Put $\sigma_{xx}=-1$ and, for $x\ne y$, let $\sigma_{xy}$ equal $1$ on $E_{\mathrm s}$, $-1$ on $E_{\mathrm o}$ and $0$ otherwise. Write $d_x=\sum_y\sigma_{xy}w_y$. Let $\mathcal H$ consist of unordered triples of distinct sites on one side with a common central neighbour.

\begin{proposition}[Cubic term]\label{prop:third}
For $V=Q_r$ or $V=V_C$ with the centre specified in Section~\ref{sec:main},
\begin{align}
 c_3(V)&=\frac12\sum_xw_xd_x^2
  +\frac16\sum_{x,y,z}\sigma_{xy}\sigma_{yz}\sigma_{zx}w_xw_yw_z
  -4\sum_{\{x,y,z\}\in\mathcal H}w_xw_yw_z .\label{eq:c3}
\end{align}
The middle sum runs over ordered triples with repetitions. For a full cube set
\[
 v_s=2^{s-1},\qquad
 \gamma_s=\frac{(2-v_s)^2+v_s(2v_s-1)^2}{324}.
\]
Then $c_3(Q_r)=(\gamma_s+O(r^{-1}))n_m r^4 q^3$. For a deleted facet and either probability in Theorem~\ref{th:deletion},
\begin{equation}\label{eq:sharp}
 \frac{-\ln p-(\ln 2)B-\Delta-\Pi}{n_m r^4 q^3}
   =\begin{cases}
     -5/432+O(1/r)&s=0,\\
     -1/81+O(1/r)&s=1,\\
      19/486+O(1/r)&s=2 .
   \end{cases}
\end{equation}
In particular the uniform order of the relative error in \eqref{eq:main} is attained along facets.
\end{proposition}
\begin{proof}
\lead{The exact identity.}
Let $g(x_1,\ldots,x_j)$ be the weight $2^{-|N(\{x_1,\ldots,x_j\})|}$ if the sites are distinct and their constraints on $Y$ are consistent, and zero otherwise. Then $g(x)=w_x$ and
\[
 j![z^j]F_V(z)=\sum_{(x_1,\ldots,x_j)\in X^j}g(x_1,\ldots,x_j).
\]
In particular $g(x,y)=w_xw_y(1+\sigma_{xy})$, including the diagonal. Let $H_{xyz}$ be one if $x,y,z$ are distinct and $\{x,y,z\}\in\mathcal H$, and zero otherwise. We claim
\[
 \frac{g(x,y,z)}{w_xw_yw_z}
 =(1+\sigma_{xy})(1+\sigma_{yz})(1+\sigma_{zx})-4H_{xyz}.
\]
A repetition or a conflict across the two sides makes both sides zero. Otherwise only same-side pairs can overlap, each at a single central face. If there are $j$ overlapping pairs, inclusion--exclusion gives a factor $2^{j-H_{xyz}}$. When $H_{xyz}=1$ we have $j=3$, and the product on the right must therefore be reduced from eight to four.

Putting $f_j=[z^j]F_V(z)$ and using $c_3=f_3-f_1 f_2+f_1^3/3$, we get
\begin{align*}
 6c_3
 &=\sum_{x,y,z}\bigl(g(x,y,z)-w_xg(y,z)-w_yg(x,z)-w_zg(x,y)+2w_xw_yw_z\bigr)\\
 &=\sum_{x,y,z} w_xw_yw_z
     \bigl(3\sigma_{xy}\sigma_{xz}+\sigma_{xy}\sigma_{yz}\sigma_{zx}-4H_{xyz}\bigr).
\end{align*}
Here we used symmetry of the ordered sum to combine the three products of two signs. Summation over $y,z$ in the first product yields $d_x^2$. The indicator counts each unordered triple six times, proving \eqref{eq:c3}.

\lead{Terms of lower order.}
In $\Gamma$ two adjacent sites have Hamming distance at most two. If $x\ne y$ are adjacent, only $O(r)$ words are within distance two of both. Indeed a word at distance exactly two from $x$ must change at least one of the at most two coordinates separating $x$ from $y$ in order to be that close to $y$. There are $O(n_m r^2)$ ordered adjacent pairs, hence $O(n_m r^3)$ ordered triangles on distinct sites. With a repeated site the sign product is nonzero for at most $O(n_m r^2)$ triples, including the constant triples. Every triple in $\mathcal H$ is a triangle. Since $|X|\le2n_m$ and $w_x\le 2q$ even in the smaller cube, the last two sums in \eqref{eq:c3} are $O(n_m r^3q^3)$.

\lead{The leading coefficient.}
In the full cube $d_x$ is constant on each of $X_-$ and $X_+$. A lower site has $(h+1)(2m-1)$ distinct same-side partners and $\binom{h+1}2$ opposite-side partners. An upper site has $2(m+1)(h-1)$ and $4\binom{m+1}2$, respectively. The opposite-side counts follow by freeing two fixed bits or fixing two stars. Including the diagonal with sign $-1$ gives
\begin{align*}
 d_-&=\alpha\bigl((h+1)(2m-1)-1\bigr)-\beta(h+1)h/2
       =r^2q\bigl((2-v_s)/9+O(1/r)\bigr),\\
 d_+&=\beta\bigl(2(m+1)(h-1)-1\bigr)-2\alpha m(m+1)
       =r^2q\bigl((2v_s-1)/9+O(1/r)\bigr).
\end{align*}
The first term in \eqref{eq:c3} is $(n_{m-1}\alpha d_-^2+n_{m+1}\beta d_+^2)/2$. Substituting $\alpha=q/2$, $\beta=v_s q/2$ and $n_{m\pm1}/n_m=1+O(1/r)$ gives the stated $\gamma_s$. The errors in the normalized rows are additive, so this argument also covers the cases where a leading row vanishes.

\lead{The difference for a facet.}
Write $n',q',s'$ for the maximum rank size, small parameter and residue in the remaining $(r-1)$-cube. Even when $s=0$ and the centre moves down one rank, the remaining rank $m$ has maximum size. Thus
\[
  \frac{n'}{n_m}=\frac{n_m-B}{n_m}=\frac{h}{2r},
  \qquad
  \frac{\delta_3}{n_m r^4 q^3}
  =\gamma_s-\frac{h}{2r}\Bigl(1-\frac1r\Bigr)^4
          \Bigl(\frac{q'}q\Bigr)^3\gamma_{s'}+O(1/r).
\]
The three substitutions are
\[
\begin{array}{c|c|c|c|r}
 s & \gamma_s &s' & q'/q & \gamma_s-\tfrac13(q'/q)^3\gamma_{s'}\\ \hline
 0&1/144&2&1&-5/432\\
 1&1/162&0&2&-1/81\\
 2&1/18 &1&2&19/486
\end{array}
\]
and \eqref{eq:localcost} with $t=3$ adds only $O(r^2q)$ after normalization. This proves \eqref{eq:sharp} for both probabilities. Finally set $\rho=n_m r^4 q^3=o(1)$ and denote the last column by $L_s$. Then
\[
 \frac{p}{2^{-B}\exp(-\Delta-\Pi)}-1
     =-L_s\rho+O(\rho/r+\rho^2).
\]
Since $aB\sim2n_m/3$ for facets and all three $L_s$ are nonzero, the order in \eqref{eq:main} cannot be replaced uniformly by $o(aBr^4q^3)$.
\end{proof}

\section{When the pair correction is necessary}\label{sec:threshold}
By Theorem~\ref{th:deletion} the question is precisely when $\Pi\to0$. We first determine its scale. A separate argument for bounded codimension is needed because the leading terms can cancel.

\subsection{Growing codimension}
\begin{lemma}\label{lem:scale}
Along any sequence with $a=r-k\to\infty$ we have, for sufficiently large $r$,
\[
                     -\Pi=\Theta(a r^2 q^2 B).
\]
The two comparison constants are absolute.
\end{lemma}
\begin{proof}
Use the notation of Section~\ref{sec:eval}. Flipping a single agreeing bit of a forbidden central face in a position fixed by $C$ gives a face with one mismatch. The inverse flips its unique mismatch. Thus
\begin{equation}\label{eq:mbar}
             \sum_t M_t=aB-H,\qquad
             (m/r)aB\le H\le aB/2 .
\end{equation}
For the bounds put $v_i=[x^i](1+x)^{a-1}(2+x)^k$. Then $B=v_m+v_{m-1}$ and $H=a v_{m-1}$. The same symmetric-sum comparison as in Lemma~\ref{lem:boundary} gives $1\le h/(2m)\le v_m/v_{m-1}\le h/m$.

Write $L_0=mq$, $U_0=h\beta$ and $v=\alpha(2m-t)$. The change from $(0,0)$ to $(1,t)$ in $f$ sends $L_0$ to $L_0+v$ and $U_0$ to $U_0-\beta$. It follows that
\[
 f(1,t)-f(0,0)=\tfrac12 v(2L_0-U_0+v)+O(rq^2).
\]
In fact the terms inside the factor $1/2$ omitted on the right are
$-3\alpha v+\beta(L_0+v-2U_0)+2\beta^2$. Uniformly for $0\le t\le m$, we have $mq/2\le v\le mq$ and $2L_0-U_0\ge-2q$. The difference is therefore positive and of order $r^2 q^2$. From \eqref{eq:closed},
\[
 \Pi=B f(0,0)-\tfrac12\bigl(S_2(Q_r)-S_2(V_C)\bigr)
             -\sum_t M_t\bigl(f(1,t)-f(0,0)\bigr),
\]
where $S_2(V)$ denotes the sum of squared site weights. The first term is $O(B r^2q^2)$ and the diagonal difference is $O(aBq^2)$ by the marked-site bound. By \eqref{eq:mbar} the last sum is $\Theta(a B r^2 q^2)$ and dominates when $a\to\infty$.
\end{proof}

\subsection{Fixed codimension and two cancellations}
\begin{lemma}\label{lem:fixedcodim}
For each fixed $a\ge1$, $|\Pi|\to\infty$. More precisely $|\Pi|=\Theta_a(r^2q^2 n_m)$ except when $(s,a)=(1,1)$ or $(2,6)$. In these two cases $\Pi/(m q^2 n_m)$ tends to $1/12$ or $772/729$, respectively.
\end{lemma}
\begin{proof}
Work on a fixed residue class $s$. In the full cube, substitution in the formula for $f$ gives
\begin{equation}\label{eq:psi-limit}
 \frac{\Psi(Q_r)}{r^2 q^2 n_m}\longrightarrow
     C_s=\frac{1+v_s^2-v_s}{18},\qquad v_s=2^{s-1}.
\end{equation}
Indeed $L_0/(rq)\to1/3$, $U_0/(rq)\to v_s/3$ and the terms involving individual squared weights are of smaller order.

For $a=1,s=0$ the smaller cube has centre $m-1$, the same $q$, residue $2$ and largest rank of size $n_m/3$. Thus $\Pi/(r^2 q^2 n_m)\to C_0-C_2/3=-1/72$. In all other cases the centre stays at $m$. The formulas of Section~\ref{sec:eval} using the original dimension still hold for $a=1$ in this situation, since every surviving lower site loses exactly one neighbour and every allowed upper site keeps all its facets.

For fixed $a$, \eqref{eq:Bbound} gives $B/n_m\to(2/3)^a$. Moreover $H/(aB)\to1/2$. For example, among the $a$ positions fixed by $C$, the number of stars for a uniform central face has a limiting $\mathrm{Bin}(a,1/3)$ law. Conditioning on meeting $C$ multiplies the mass at $t$ by a factor proportional to $2^t$, giving a limiting $\mathrm{Bin}(a,1/2)$ law. The conditional mean is $H/B$. Since $t\le a-1$ in the sum in \eqref{eq:closed}, the preceding calculation of $f(1,t)-f(0,0)$ gives
\[
 \frac{f(1,t)-f(0,0)}{r^2q^2}\to D_s=\frac{3-v_s}{18},
 \qquad
 \frac{\Pi}{r^2q^2 B}\to C_s-\frac a2 D_s.
\]
For $s=0,1,2$ the potential zeros $2C_s/D_s$ are $3/5,1,6$, respectively. Thus the only cases left are $(s,a)=(1,1)$ and $(2,6)$. All nonzero limits imply divergence in absolute value since $q^2 n_m=q\rc\to\infty$.

In the two exceptional cases we compute the next coefficient. Write $W_t$ for the fraction of all central faces meeting $C$ and having $t$ stars in the positions fixed by $C$. Choosing the $m$ stars uniformly, then assigning the fixed bits, gives
\[
 W_t=\binom at\frac{(m)_t(h)_{a-t}}{(r)_a}\,2^{t-a},
 \qquad B=n_m\sum_{t=0}^a W_t,\qquad M_t=n_m(a-t)W_t ,
\]
where the last identity uses the bit flip in \eqref{eq:mbar}, with $M_a=0$. Expanding the fixed number of factors gives
\begin{align*}
 W_t&=\frac{\binom at}{3^a}\left(1+\frac{d_t}{m}+O_a(m^{-2})\right),\\
 d_t&=-\binom t2+\frac{(a-t)s-\binom{a-t}2}{2}
                      -\frac{as-\binom a2}{3}.
\end{align*}
Indeed the coefficient of $1/m$ in $(cm+s)_i/(cm)^i$ is $(is-\binom i2)/c$.

Set $A_t=((1+a-t)f(0,0)-(a-t)f(1,t))/q^2$. This is a polynomial in $m$ of degree at most two, since $\alpha/q=1/2$ and $\beta/q=v_s/2$. By \eqref{eq:closed},
\[
          \frac{\Pi}{q^2 n_m}=\sum_{t=0}^a W_t A_t+O_a(1),
\]
the bounded term coming from the diagonal. To display the arithmetic let $\langle g_t\rangle=\sum_{t=0}^a\binom at g_t$ and let $[m^i]$ extract a polynomial coefficient. Substituting $h=2m+s$ gives
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$(s,a)$ & $\langle[m^2]A_t\rangle$ & $\langle[m]A_t\rangle$ &
 $\langle d_t[m^2]A_t\rangle$ & $\displaystyle\lim_{m\to\infty}\Pi/(m q^2 n_m)$\\
\midrule
$(1,1)$ & $0$ & $1/2$ & $-1/4$ & $1/12$\\
$(2,6)$ & $0$ & $880$ & $-108$ & $772/729$\\
\bottomrule
\end{tabular}
\end{center}
For example, for $(s,a)=(2,6)$ the quadratic and linear coefficients of $A_t$ are $(t-3)/2$ and $(73+t-2t^2)/4$ respectively. The last column is the sum of the preceding two divided by $3^a$. Both limits are positive, completing the proof.
\end{proof}

The sign can matter. For $r=3m+2$, $a=1$, the formula just proved gives
\[
              \frac{\Pi}{r^2 q^2 n_m}\longrightarrow
                       \frac23(C_2-D_2/2)=\frac5{54}.
\]
Thus omitting $\Pi$ in this example would overestimate the probability by an unbounded factor.

\subsection{Locating the transition}
\begin{proof}[Proof of Theorem~\ref{th:threshold}]
Let $\theta=k/r$ and $x=x(\theta)$ as in \eqref{eq:rate}. Then $1/2\le x\le1$ and
\begin{equation}\label{eq:saddle}
   (1-\theta)\frac{x}{1+x}+\theta\frac{x}{2+x}=\frac13 .
\end{equation}
For independent variables $D_1\sim\mathrm{Bin}(a,x/(1+x))$ and $D_2\sim\mathrm{Bin}(k,x/(2+x))$, the probability generating function gives the exact identity
\[
 B=(1+x)^a(2+x)^k x^{-m}\,\pr(D_1+D_2=m).
\]
The sum has mean $r/3$ by \eqref{eq:saddle}. Set
\[
 u=\frac{x}{1+x},\qquad w=\frac{x}{2+x},\qquad
 \sigma^2=(1-\theta)u(1-u)+\theta w(1-w).
\]
We need a uniform estimate that still holds after removal of a bounded number of trials. Let $S$ be a sum of $n$ independent Bernoulli variables with probabilities $p_i\in[1/5,1/2]$. Write $\mu=\E S$ and $\rho^2=\mathrm{Var}(S)/n$. For integer $j$ with $|j-\mu|\le 5$, we claim
\begin{equation}\label{eq:lclt}
         \pr(S=j)=\frac{1+O(1/n)}{\sqrt{2\pi n\rho^2}} .
\end{equation}
Indeed, with $\phi_p(t)=e^{-ipt}(1-p+pe^{it})$, integration of the Fourier modes gives this mass as
\[
 \frac{1}{2\pi\sqrt n}\int_{-\pi\sqrt n}^{\pi\sqrt n}
     e^{i(\mu-j)y/\sqrt n}\prod_{i=1}^n\phi_{p_i}(y/\sqrt n)\,dy .
\]
For $|t|\le\pi$,
$|\phi_p(t)|^2=1-4p(1-p)\sin^2(t/2)\le e^{-c t^2}$ uniformly. The contribution from $|y|>n^{1/12}$ inside the integral is exponentially small in $n^{1/6}$. Near zero the logarithm defined by its series about $1$ gives
\[
 \ln\phi_p(t)=-p(1-p)t^2/2-i p(1-p)(1-2p)t^3/6+O(t^4),
\]
with uniform remainder. Put $B_3=n^{-1}\sum_i p_i(1-p_i)(1-2p_i)$ and $P(y)=(\mu-j)y-B_3 y^3/6$. On $|y|\le n^{1/12}$ the integrand is
\[
 e^{-\rho^2 y^2/2}\left(1+\frac{iP(y)}{\sqrt n}
                  +O\left(\frac{y^2+y^4+y^6}{n}\right)\right).
\]
Here $P(y)/\sqrt n=o(1)$ uniformly on this range. Its odd contribution integrates to zero. Since $\rho^2$ is bounded away from zero, the integrated error is $O(1/n)$ and the Gaussian integral gives \eqref{eq:lclt}.

Apply \eqref{eq:lclt} with $S=D_1+D_2$, $n=r$, $j=m$. Using $m=(r-s)/3$ and $h=(2r+s)/3$ gives
\begin{equation}\label{eq:critical}
       r^3 q^2 B=\frac{(x/4)^{s/3}}{\sqrt{2\pi\sigma^2}}\,
          r^{5/2}\exp\{r f_*(k/r)\}\bigl(1+O(1/r)\bigr).
\end{equation}
By \eqref{eq:saddle} the derivative in $x$ of the expression on the right of \eqref{eq:rate} vanishes at $x(\theta)$. Thus
\[
 f_*'(\theta)=\ln\frac{2+x}{1+x}>0,\qquad
 f_*(0)=\ln(3/4),\qquad f_*(1)=\ln(3/2^{4/3}).
\]
This proves existence and uniqueness of $\theta_*$. The function has bounded second derivative and its first derivative is bounded away from zero. Taylor expansion gives
\[
     r f_*(k_*(r)/r)+\tfrac52\ln r=O((\ln r)^2/r).
\]
The mean value theorem now shows that $r f_*(k/r)+\tfrac52\ln r$ tends to $-\infty$ exactly when $k-k_*(r)\to-\infty$, with the analogous conclusions for bounded offsets and for $+\infty$.

Theorem~\ref{th:deletion} gives $\ln(p/(2^{-B}\exp(-\Delta)))=-\Pi+o(1)$ uniformly. Thus the first equivalence in \eqref{eq:threshold} amounts to $\Pi\to0$ if and only if $r^3q^2B\to0$. Lemma~\ref{lem:boundary} gives sufficiency. For necessity, suppose $\Pi\to0$ but $r^3q^2 B$ stays bounded below by a positive constant on a subsequence. Pass to a further subsequence with $k/r\to\theta_0$. If $\theta_0<1$, then $a$ is of order $r$, contradicting Lemma~\ref{lem:scale}. If $\theta_0=1$, \eqref{eq:critical} grows exponentially. Pass to a subsequence on which $a$ is fixed or tends to infinity. In the first case use Lemma~\ref{lem:fixedcodim}, and in the second use Lemma~\ref{lem:scale}, since even $r^2q^2B$ grows exponentially. Both cases contradict $\Pi\to0$.

At bounded offsets, $a$ is of order $r$ and \eqref{eq:critical} is bounded above and away from zero. Lemma~\ref{lem:scale} then bounds $-\Pi$ above and away from zero. At offsets tending to $+\infty$, \eqref{eq:critical} diverges. Along every subsequence on which $a\to\infty$ we have $-\Pi\to+\infty$, by the same split at $\theta_0=1$. At fixed $a$ and $s$, Lemma~\ref{lem:fixedcodim} and its proof show that $\Pi\to+\infty$ precisely for the pairs in $\mathcal E$ and $\Pi\to-\infty$ for all other pairs. Indeed the sign is given by $2C_s/D_s-a$ in the nonzero cases with unchanged centre, and the two cancellations leave a positive coefficient. The changed centre gives a negative sign. Every subsequence has a further subsequence of one of these types, proving the stated conclusions.
\end{proof}

The numerical constants in Section~\ref{sec:main} are for orientation. They can be recovered by writing $\theta=1+(2x^2-2)/(3x)$ in \eqref{eq:rate} and bisecting on $[1/2,1]$. For example $0.74109458232080<x(\theta_*)<0.74109458232081$. One may check the two signs using
\[
  \ln u=2\sum_{j=0}^{47}\frac{z^{2j+1}}{2j+1}+E,\qquad
  z=\frac{u-1}{u+1},\qquad |E|\le\frac{2|z|^{97}}{97(1-z^2)},
\]
which follows by integrating the geometric series. The criterion itself uses only the implicit constants in \eqref{eq:rate}.

\subsection{The profile and its rate of convergence}
Use $u,w,\sigma^2$ as above at $\theta=k/r$. Define
\begin{align*}
 \tau&=(1-\theta)u,\qquad \zeta=\tfrac13-\tfrac12\tau,\qquad
 \lambda=f_*'(\theta_*),\\
 K_s(\theta)&=\frac{(x/4)^{s/3}}{\sqrt{2\pi\sigma^2}}\,
 \frac{(1-\theta-\tau)\zeta}{2}
 \left(\frac{2-v_s}{3}+\zeta\right),\qquad v_s=2^{s-1}.
\end{align*}
The function $K_s$ is smooth on $[0,1]$ and $K_s(\theta)\asymp 1-\theta$, since $1-\theta-\tau=(1-\theta)(1-u)$, $\tau\le1/3$ by \eqref{eq:saddle} and $v_s\le2$.

\begin{corollary}[Quantitative profile]\label{cor:profile}
For $\mathcal R=p/(2^{-B}\exp(-\Delta))$, uniformly as $a=r-k\to\infty$,
\begin{equation}\label{eq:logprofile}
 \ln\mathcal R=K_s(k/r)\,r^{5/2}\exp\{r f_*(k/r)\}\bigl(1+O(1/a)\bigr).
\end{equation}
In particular $\ln\mathcal R\sim K_s(\theta_*)e^{\lambda y}$ for $y=k-k_*(r)=o(\sqrt r)$. For every fixed $L$ and $|y|\le L$,
\begin{equation}\label{eq:bounded}
 \ln\mathcal R= K_s(\theta_*) e^{\lambda y}
   \left(1+\frac{f_*''(\theta_*)c_*^2}{2}\frac{(\ln r)^2}{r}
                   +O_L\left(\frac{\ln r}{r}\right)\right).
\end{equation}
\end{corollary}
\begin{proof}
Condition $D_1$ on $D_1+D_2=m$. Its conditional law on feasible $t$ is
\[
 \nu_t=\frac{\binom at\binom{k}{m-t}2^{k-m+t}}{B},\qquad
 M_t=(a-t)B\nu_t ,
\]
where $M_a=0$ if $t=a$ is feasible. For $1\le i\le3$ and $i\le a$, prescribing $i$ successes in the first block gives
\[
 \E_\nu[(t)_i]=(a)_i u^i
    \frac{\pr(\mathrm{Bin}(a-i,u)+D_2=m-i)}
         {\pr(D_1+D_2=m)}
    =(a)_i u^i (1+O(1/r)).
\]
The remaining binomial variable is independent of $D_2$. The new target is within four of its sum's mean, and the variance changes by $O(1)$, so \eqref{eq:lclt} applies to both probabilities. When $a<i$ the factorial moment vanishes. It follows that
$\E_\nu[(t/r)^i]=\tau^i+O(1/r)$ for $1\le i\le3$, by expanding ordinary powers in falling factorials.

In the proof of Lemma~\ref{lem:scale} divide the formula for $-\Pi$ by $r^3q^2B$. The central and diagonal terms have sizes $O(1/r)$ and $O(1/r^2)$, respectively. Since $v/(rq)=1/3-t/(2r)+O(1/r)$ and $(2L_0-U_0)/(rq)=(2-v_s)/3+O(1/r)$, the remaining sum, up to $O(1/r)$, is the expectation at $z=t/r$ of the cubic polynomial
\[
      \frac{(1-\theta-z)(1/3-z/2)}{2}
                    \left(\frac{2-v_s}{3}+\frac13-\frac z2\right).
\]
Its coefficients are bounded, so the expectation equals its value at $\tau$ plus $O(1/r)$. This value is of order $a/r$. Theorem~\ref{th:deletion} gives a further error $O(arq)$ on the normalized scale, which is $o(1/r)$. Equation \eqref{eq:critical} now gives \eqref{eq:logprofile}.

Write $b=y-c_*\ln r$. Since $k/r=\theta_*+b/r$, Taylor's formula gives
\[
  r f_*(k/r)+\tfrac52\ln r
      =\lambda y+\frac{f_*''(\theta_*)b^2}{2r}+O(|b|^3/r^2).
\]
For $y=o(\sqrt r)$ the last two terms vanish and $K_s(k/r)=K_s(\theta_*)+O(|b|/r)$. For bounded $y$ substitute $b^2=c_*^2(\ln r)^2+O_L(\ln r)$ and expand the exponential, giving \eqref{eq:bounded}. The coefficient displayed there is nonzero, since $x'(\theta)>0$ by the quadratic equation and $f_*''(\theta)=-x'(\theta)/((2+x)(1+x))$.
\end{proof}
At bounded offsets the factor itself is $\exp\{K_s(\theta_*)e^{\lambda y}+o(1)\}$. The offset uses the integer $k$ and the real threshold. Rounding the threshold first would generally change this factor. For growing offsets \eqref{eq:logprofile} estimates the logarithm, so exponentiating its leading term need not give a multiplicative equivalent for $\mathcal R$.

\begingroup\small\raggedright

\endgroup
\end{document}